\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,microtype}
\usepackage{enumitem}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\usepackage[hidelinks]{hyperref}
\hypersetup{linkbordercolor={0 0 0},citebordercolor={0 0 0},urlbordercolor={0 0 0}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Lip}{\operatorname{Lip}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\hspace{.15em}#1}}
\hypersetup{pdftitle={Topology and average error for Lipschitz autoencoders},pdfauthor={Zijun Meng},pdfkeywords={Lipschitz autoencoders, Hausdorff content, intrinsic dimension, metric distortion}}
\title[Topology and Lipschitz autoencoders]{Topology and average error for Lipschitz autoencoders}
\author{Zijun Meng}
\date{2 January 2027}

\begin{document}
\begin{abstract}
Let a smooth closed connected $d$-manifold $M$ be encoded continuously into $\R^d$ and decoded continuously into its ambient Euclidean space. We prove that if $H_a(M;\F)\ne0$ for $1\le a\le d/2$, then the set of points with reconstruction error above a fixed positive level contains a compact connected set of uniformly positive $a$-dimensional Hausdorff content. The proof realizes a nonembeddable complex by chains in $M$ and pulls the chains back under small perturbations of the identity. For maps with Lipschitz constants at most $L$, this gives a lower bound of order $L^{-2(d-a)}$ on mean squared error. The bounds match on products of two positive-dimensional spheres, tori of dimension at least two and all nonspherical closed surfaces. Connectedness also gives a sharp sample size for exact interpolation, up to constant factors. Under a density bounded above and below, the scale is $L^{2d}$ in the presence of nonzero intermediate mod-two homology and $L^{2d}\log L$ on the sphere. Above these scales we give empirical loss lower bounds uniform over the choice of maps.
\end{abstract}
\maketitle

\section{Introduction and main results}

A continuous map from a closed $d$-manifold into $\R^d$ must identify distinct points. For reconstruction this poses a quantitative question. How much of the manifold must be reconstructed poorly? A small cap can carry all the error on a sphere. On a torus of dimension at least two, every continuous encoder and decoder leave a connected set of large errors whose diameter is bounded below independently of the maps. We prove a higher-dimensional version of this distinction and show how it changes the number of observations needed to detect the error.

\subsection{A connected set of large errors}
Throughout, $M^d\subset\R^D$ is a fixed smooth, compact, connected manifold without boundary, with $d\ge1$. All distances are Euclidean, including the induced chordal distance on $M$. For continuous maps
\[
 E\colon M\longrightarrow\R^d,\qquad D_0\colon\R^d\longrightarrow\R^D,
 \qquad e(x)=\|D_0(E(x))-x\|,
\]
write $B_\epsilon=\{x\in M:e(x)\ge\epsilon\}$. For $A\subset M$ use the convention
\[
 \mathcal H^a_\infty(A)=
 \inf\left\{\sum_i r_i^a:A\subset\bigcup_i B_M(x_i,r_i),\ x_i\in M,\ r_i>0\right\},
\]
where the balls are open and the covers are countable. All homology and chains use coefficients in the field $\F$ of two elements.

\begin{theorem}[Connected error set]\label{th:connected}
Suppose $1\le a\le d/2$ and $H_a(M;\F)\ne0$. There are $\epsilon,c>0$ depending only on the embedded manifold and $a$ such that for every continuous $E,D_0$ the set $B_\epsilon$ contains a compact connected subset $C$ with
\[
 \mathcal H^a_\infty(C)\ge c .
\]
\end{theorem}

In particular, covering this single set by balls of radius $h$ requires at least $ch^{-a}$ balls. Poincar\'e duality over $\F$ shows that the hypothesis holds for some such $a$ whenever there is any nonzero homology in degrees $1,\ldots,d-1$.

\subsection{Population loss}
Let $\mu$ be a probability measure with density bounded above and below by positive constants relative to induced Riemannian volume. For $L\ge1$ set
\[
 \mathcal A_L=\{(E,D_0):\Lip(E),\Lip(D_0)\le L\},\qquad
 R_M(L)=\inf_{\mathcal A_L}\int_M e(x)^2\,d\mu(x).
\]
The class contains all maps satisfying these bounds. The estimates concern approximation with an intrinsic-dimensional latent space and impose no architecture or training rule. We use $\lesssim$ and $\asymp$ for one-sided and two-sided bounds up to positive constants independent of $L$ and sample size $n$. Constants may depend on $M$, the indicated dimensions and the density bounds.

\begin{theorem}[Population bounds]\label{th:main}
As $L\to\infty$, the following estimates hold.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item Every $M$ satisfies $R_M(L)\gtrsim L^{-2d}$. Under the hypotheses of Theorem~\ref{th:connected}, writing $b=d-a$, we have $R_M(L)\gtrsim L^{-2b}$.
\item If $0\le k<d/2$ is an integer and $TM$ is trivial on the $k$-skeleton of a smooth triangulation of $M$, then $R_M(L)\lesssim L^{-2(k+1)}$.
\end{enumerate}
\end{theorem}

The scale in the lower bounds comes from $\Lip(e)\le1+L^2$. Each large error persists on a ball of radius comparable to $L^{-2}$. For the upper bound we construct a single chart near a skeleton and expand its domain by reparametrizing the triangulation. The choice $k=0$ is always available. Additional charts on spheres and products yield the following sharp orders, proved in Section~\ref{sec:upper}.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Manifold & Order of $R_M(L)$\\
\midrule
$S^d$ & $L^{-2d}$\\
Closed connected surface other than $S^2$ & $L^{-2}$\\
$S^a\times S^b$, $1\le a\le b$ & $L^{-2b}$\\
Parallelizable $M$ with $H_{\lfloor d/2\rfloor}(M;\F)\ne0$, $d\ge2$ &
$L^{-2\lceil d/2\rceil}$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Empirical loss and distortion}
Let $X_1,\ldots,X_n$ be independent with law $\mu$, and put
\[
 \widehat R_n(L)=\inf_{\mathcal A_L}\frac1n\sum_{i=1}^n e(X_i)^2 .
\]
Exact interpolation means that some pair in $\mathcal A_L$ reconstructs every $X_i$ exactly. We allow the maps to depend on all the observations. High probability means probability tending to one as $L\to\infty$ along any sequence of sample sizes in the stated range.

\begin{theorem}[Sample size for interpolation]\label{th:emp}
There are positive constants $c,C,c_1,c_2$ such that the following hold for sufficiently large $L$.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item On every $M$, exact interpolation is possible with high probability if $n\le cL^{2d}$.
\item Under the hypotheses of Theorem~\ref{th:connected}, if $n\ge CL^{2d}$ then
\[
 \Prob\bigl\{\widehat R_n(L)\ge c_1 L^{-2(d-a)}\bigr\}
 \ \ge\ 1-\exp\bigl(-c_2 n L^{-2(d-a)}\bigr).
\]
In the nonspherical cases of the table the matching empirical upper bound holds with high probability, using the $a$ giving the displayed population rate.
\item On $S^d$, exact interpolation is possible with high probability if $n\le cL^{2d}\log L$. If $n\ge CL^{2d}\log L$ then $\widehat R_n(L)\asymp L^{-2d}$ with high probability.
\end{enumerate}
\end{theorem}

For example, on a closed connected surface the difference is visible in both approximation and sampling. On $S^2$ the population loss is of order $L^{-4}$ and the sample scale is $L^4\log L$. On every other such surface the loss is of order $L^{-2}$ and the sample scale drops to $L^4$.

For a finite set $X\subset M$ of at least two points let $c_d(X)$ be the minimum of $\Lip(f)\Lip(f^{-1})$ over injections $f\colon X\to\R^d$, with inverse on $f(X)$. This is multiplicative distortion. The minimum exists by fixing one image point at the origin, normalizing $\Lip(f)=1$ and taking a convergent subsequence with bounded inverse constants.

\begin{corollary}[Distortion of a random sample]\label{cor:dist}
For $X=\{X_1,\ldots,X_n\}$, with probability tending to one as $n\to\infty$ we have
\[
 c_d(X)\asymp
 \begin{cases}
 n^{1/d} & \text{if some intermediate }H_a(M;\F)\ne0,\\
 (n/\log n)^{1/d} & \text{if } M=S^d .
 \end{cases}
\]
\end{corollary}

\begin{proof}
Exact interpolation implies $c_d(X)\le L^2$ by restriction of $E$ and $D_0$. Conversely, rescale the image of a minimizing embedding to equalize the two Lipschitz constants at $\sqrt{c_d(X)}$. Kirszbraun's extension theorem extends the two maps separately to the required domains. Thus $c_d(X)\le L^2$ is equivalent to exact interpolation. In Theorem~\ref{th:emp} choose $L$ to be a sufficiently small or sufficiently large constant times $n^{1/(2d)}$ in the first case and $(n/\log n)^{1/(2d)}$ in the second. In the latter case $\log L\asymp\log n$.
\end{proof}

\subsection{Prior work and proof strategy}
Batson et al.~\cite{batson} describe how topology shapes autoencoder failures on examples including spheres and tori. Kvalheim and Sontag~\cite[Theorem~2 and Remark~10]{ks} give a worst-case reconstruction bound and explain how Lipschitz regularity controls the size of the exceptional region. Their integrated loss result~\cite[Corollary~1]{ks2} allows arbitrarily accurate approximation when there is no fixed Lipschitz budget. We ask when the geometry forces many separated large errors under a common budget. Related work of Adams et al.~\cite{adams} quantifies the discontinuity required of an injective map.

The spherical distortion order serves as a benchmark. Sidiropoulos et al.~\cite[Section~6]{sid} analyze finite subsets of the two-sphere and explicitly observe that their arguments and conclusions extend to arbitrary dimension. Coupled with covering radius estimates such as those of Reznikov and Saff~\cite{rez}, this gives the spherical scale in Corollary~\ref{cor:dist}. Chordal and geodesic metrics on the sphere are bi-Lipschitz equivalent. We include a direct proof under the stated density bounds, together with empirical loss estimates above the interpolation scale.

The argument for intermediate homology has three steps. Section~\ref{sec:complex} uses two cycles meeting once to realize a self-dual complex by chains on $M$. Its mod-two van Kampen obstruction prevents such a realization in $\R^d$. Section~\ref{sec:connected} proves that the set of large errors must meet the inverse images of these chains under every sufficiently small transverse perturbation of the identity. Moving separated pieces of the error set independently then gives Theorem~\ref{th:connected}. In Section~\ref{sec:sample} we count connected subsets of a deterministic net. This is where connectedness removes the logarithmic factor that arises when one must control every individual ball.

\section{Realizing a self-dual complex by chains}\label{sec:complex}

For a finite simplicial complex $K$, write $C_*(K)$ for simplicial chains and $S_*(Y)$ for singular chains in a space $Y$. A \emph{homological almost embedding} in $Y$ is a chain map $C_*(K)\to S_*(Y)$ taking each vertex to a zero-chain of odd augmentation and taking disjoint simplices to chains with disjoint supports. Support means the union of the images of the singular simplices with nonzero coefficient. Simplicial chains on a triangulated subset of $Y$ give singular chains by ordering the vertices once and using the induced order on every simplex.

Let $1\le a\le b$ and $a+b=d$. We first construct the complex and verify the obstruction in Euclidean space. We then realize its chains on $M$ with explicit control of their supports.

\subsection{The obstruction in Euclidean space}
Take disjoint vertex sets $A,B$ of sizes $a+1,b+1$ and set $V=A\cup B$. We use the same letters for the full simplices. With $*$ denoting join and a superscript in parentheses denoting a skeleton, put
\[
 W=\partial A*\partial B,\qquad K_0=W^{(b)}\cup A\cup B,\qquad
 H=\{\sigma\subseteq V: V\setminus\sigma\notin K_0\}.
\]
Adjoin a new vertex $p$ and set $K=K_0\cup(p*H)$. The sphere $W$ has dimension $d-1$. No face of $H$ contains $A$ or $B$. All proper subsets of either simplex belong to $H$. A face of $W$ meeting both vertex sets belongs to $H$ precisely when its cardinality is at most $a$, by counting the vertices of its complement. Consequently $H\subseteq W^{(b)}$, $\dim H\le b-1$, and $A,B$ are maximal faces of the $b$-complex $K$.

Exactly one of each pair of complementary subsets of $V\cup\{p\}$ belongs to $K$. This is Alexander self-duality. The complex is in the classical nonembeddable family of Schild~\cite{schild}, also described in \cite[Theorem~4.5]{unavoidable}. We give the parity computation because the application requires the obstruction for chain maps.

\begin{lemma}\label{lem:nonembedding}
The complex $K$ has no homological almost embedding in $\R^d$.
\end{lemma}
\begin{proof}
The unordered deleted product consists of cells $\{\sigma,\tau\}$ indexed by disjoint nonempty faces, each obtained from $\sigma\times\tau$ by identifying it with $\tau\times\sigma$ under exchange of factors. Its dimension is at most $d$, since two disjoint faces covering all $d+3$ vertices would contradict self-duality. Let $\Omega$ be the sum of all cells with $\dim\sigma+\dim\tau=d$. It is a mod-two cycle. Indeed, for a cell of dimension $d-1$ there are two unused vertices $u,v$. Exactly one of $\sigma\cup\{u\}$ and $\tau\cup\{v\}$ is a face, and exactly one of $\sigma\cup\{v\}$ and $\tau\cup\{u\}$ is a face. There are therefore exactly two cofaces of dimension $d$.

Let $\xi$ denote the line bundle associated to the double cover by the ordered deleted product, with exchange acting by sign. The mod-two van Kampen class in degree $d$ is $w_1(\xi)^d$, equivalently the mod-two Euler class of $\xi^{\oplus d}$. For a map $f\colon |K|\to\R^d$ the difference $f(x)-f(y)$ defines a section of this bundle. When the section has isolated transverse zeros in the interiors of $d$-cells and none on the lower skeleton, its evaluation on $\Omega$ counts the zeros modulo two. Indeed the obstruction on each such cell is the mod-two degree of the normalized section on the cell boundary, equal to the sum of the local degrees at its zeros.

View $S^d$ as two closed $d$-balls glued along their boundary. Identify $W$ with that boundary using the join of the unit spheres in $\R^a$ and $\R^b$. Cone $H$ to the center $p$ of the first ball. Map $A$ and $B$ to the two coordinate disks of the second ball, with their prescribed boundaries. The only intersection of disjoint faces is the transverse meeting of the interiors of $A$ and $B$ at the second center. Choose radial identifications of the simplex boundaries with the two spheres. The disk extensions can be taken linear near their centers by interpolating the radii monotonically along each ray. Remove an interior point of the second ball with both coordinate blocks nonzero. It lies on neither disk, and the rest of the image is in the first closed ball. Identify the punctured sphere with $\R^d$. The evaluation is one. Proposition~12 of the full version of Goaoc et al.~\cite{goaoc} now excludes a homological almost embedding.
\end{proof}

\subsection{Two cycles with a single point of intersection}
\begin{lemma}\label{lem:wit}
If $H_a(M;\F)\ne0$, there are a finite triangulated subset $Q\subset M$ of dimension at most $b$ and a chain map
\[
 \gamma\colon C_*(K)\longrightarrow C_*(Q)
\]
taking vertices to single vertices. For each nonempty face $\sigma$ of $K$ there is a closed subcomplex $Q_\sigma\subset Q$ supporting $\gamma(\sigma)$ and the images of its subfaces. If $\sigma\cap\tau=\varnothing$ then $Q_\sigma\cap Q_\tau=\varnothing$. Each closed simplex of $Q$ is smoothly embedded, with a smooth extension to a neighborhood in its affine span.
\end{lemma}
\begin{proof}
Choose a finite smooth triangulation $T$ compatible with the piecewise linear structure of $M$. Here we use the smooth triangulation theorem of Cairns and Whitehead, so simplex links are piecewise linear spheres and the parametrizations are smooth embeddings on closed simplices. Choose an $a$-cycle $Z$ having the fewest simplices among all cycles representing nonzero classes in $H_a(M;\F)$. No nonempty proper subchain is a cycle. An essential subcycle would contradict minimality directly, and removing a null-homologous subcycle would preserve the class while decreasing the support. Thus the space of $a$-cycles of the subcomplex $P$ generated by the support of $Z$ is spanned by $Z$.

Fix an $a$-simplex $\sigma_0$ of $Z$. By duality of homology and cohomology over a field choose a cocycle $\alpha$ on $T$ with $\alpha(Z)=1$. Let $u$ be the cochain on $P$ equal to one on $\sigma_0$ and zero on the other $a$-simplices. The cochain $\alpha|_P-u$ annihilates $\ker\partial_a$ on $P$, so it belongs to the image of the transpose of $\partial_a$. In other words, $\alpha|_P-u=\delta\beta$ for some $(a-1)$-cochain on $P$. Extend $\beta$ by zero over the other simplices of $T$. Replacing $\alpha$ by $\alpha-\delta\beta$ gives $\alpha|_P=u$.

For each $a$-simplex $\sigma$, its closed dual cell $\sigma^*$ is the union of the barycentric simplices given by maximal flags of cofaces beginning at $\sigma$, together with their faces. It is a $b$-ball. Its boundary chain is the sum of $\tau^*$ over the $(a+1)$-cofaces $\tau$ of $\sigma$, since all faces internal to the ball cancel in pairs. Thus
\[
 Y=\sum_{\dim\sigma=a}\alpha(\sigma)\,\sigma^*
\]
is a $b$-cycle by the cocycle equation. The cell $\sigma^*$ meets the primal $a$-skeleton only at the barycenter of $\sigma$. Consequently the supports of $Z$ and $Y$ meet at exactly one point $z$, the barycenter of $\sigma_0$.

In the barycentric subdivision the link of $z$ is
\[
 \operatorname{sd}(\partial\sigma_0)*
 \operatorname{sd}(\operatorname{lk}_T\sigma_0).
\]
The two factors are piecewise linear spheres of dimensions $a-1$ and $b-1$, respectively. Locally the two cycles are the cones from $z$ on these factors. Choose a small closed piecewise linear ball $U$ about $z$ by truncating the star radially, small enough to miss every simplex of either subdivided cycle that does not contain $z$. Identify $\partial U$ with $W$ by piecewise linear identifications of the two factors with $\partial A$ and $\partial B$. In $U$ realize $p*H$ by coning to $z$, with $W^{(b)}$ on the boundary.

The parts $Z'$ and $Y'$ remaining after excising the interior of $U$ are disjoint. Their boundary chains are exactly the fundamental chains on the two factor spheres, since each removed piece was a cone on its factor. Each remaining chain meets $\partial U$ only along its own boundary. Assign $Z'$ to $A$ and $Y'$ to $B$, keeping the geometric realization just described on all other faces. Since $A$ and $B$ are maximal, the two boundary identities give all the additional chain-map equations. The support of $Z'$ misses every realized face disjoint from $A$, as such a face can meet $\partial U$ only in the opposite factor, or miss it altogether. The same holds for $Y'$ and $B$.

Take a common finite subdivision of these polyhedra subordinate to $T$, so the chains on coinciding boundaries use identical subdivisions. Let $Q$ be their union and $Q_\sigma$ the union of the supports assigned to $\sigma$ and its subfaces. This gives the asserted disjointness. Each simplex of $Q$ is affine in the parameter simplex of some original simplex of $T$. The smooth triangulation hence supplies the required local extensions.
\end{proof}

\section{Pullback and connectedness}\label{sec:connected}

The key point is that a small smooth perturbation of the identity may move many pieces of a compact set independently. Such a perturbation can fold the manifold. The following lemma supplies a replacement for transporting the chains by an inverse map.

\begin{lemma}[Transverse pullback of simplicial chains]\label{lem:pullback}
Suppose $Q$ is as in Lemma~\ref{lem:wit} and $g\colon M\to M$ is smooth, of mod-two degree one, and transverse to every open simplex of $Q$, including the vertices. There is a chain map
\[
 P_g\colon C_*(Q)\longrightarrow S_*(M)
\]
such that $P_g(\sigma)$ is supported in $g^{-1}(\sigma)$ for each closed simplex $\sigma$. The image of each vertex has odd augmentation.
\end{lemma}
\begin{proof}
For a closed $j$-simplex $\sigma$ put $N_\sigma=g^{-1}(\sigma)$. At a point $x\in N_\sigma$ let $g(x)$ lie in the relative interior of a face of codimension $r$ in $\sigma$. In smooth local coordinates extending the affine coordinates of the simplex, $\sigma$ is locally defined by $d-j$ normal equations and $r$ inequalities, all active at $g(x)$. The open face is given locally by setting all $d-j+r$ coordinates to zero. Transversality to that face says that these coordinate functions composed with $g$ have independent differentials at $x$. The submersion theorem gives the local model $[0,\infty)^r\times\R^{j-r}$ for $N_\sigma$. It is a compact $j$-manifold with corners, possibly empty, with boundary the union of $N_\tau$ over the facets $\tau$ of $\sigma$.

We construct $P_g(\sigma)$ inductively so that it also represents the relative fundamental class of $(N_\sigma,\partial N_\sigma)$ over $\F$. For vertices take the sum of all inverse images. They are regular preimages and their number is odd by the degree formula. If $j>0$, the chain
\[
 z_\sigma=\sum_{\tau\text{ facet of }\sigma}P_g(\tau)
\]
is a cycle in $\partial N_\sigma$ by the induction hypothesis and $\partial^2=0$. It represents the fundamental class of the boundary. Indeed, every boundary component meets the inverse image of the relative interior of some facet, by the local model. At any such point just one summand contributes and its local class is the generator. This determines the top-dimensional class on each component, also for a zero-dimensional boundary.

Choose a singular representative $u_\sigma$ of the relative fundamental class. The boundary homomorphism sends this class to $[\partial N_\sigma]$, so $\partial u_\sigma-z_\sigma$ bounds a $j$-chain $v_\sigma$ in $\partial N_\sigma$. Put $P_g(\sigma)=u_\sigma-v_\sigma$. This preserves the relative class and gives the exact boundary $z_\sigma$. Closed components use their ordinary fundamental classes and empty preimages contribute zero. The choices on common faces are unchanged, which completes the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:connected}]
Let $\pi$ be nearest-point projection on a tubular neighborhood of $M$. By finiteness and disjointness in Lemma~\ref{lem:wit}, there is $\eta>0$ such that carriers of disjoint nonempty faces have distance at least $\eta$. Set $\epsilon=\eta/8$ and $B=B_\epsilon$.

\emph{An unavoidable intersection.}
We claim that for every smooth $g$ transverse as in Lemma~\ref{lem:pullback} and sufficiently uniformly close to the identity,
\begin{equation}\label{eq:hit}
 g(B)\cap Q\ne\varnothing .
\end{equation}
In fact, impose $\|g-\mathrm{id}\|_\infty<\eta/8$ and also require this norm to be less than a tubular radius. Projecting the straight-line homotopy by $\pi$ gives degree one modulo two. If $g(B)$ missed $Q$, all the inverse images $g^{-1}(Q_\sigma)$ would lie outside $B$, and carriers of disjoint faces would have inverse images at distance at least $3\eta/4$. Two points there with equal code would have distance at most the sum of their errors, less than $2\epsilon$. Thus $E$ maps these inverse images to disjoint sets. The composite chain map
\[
 C_*(K)\xrightarrow{\ \gamma\ }C_*(Q)
 \xrightarrow{\ P_g\ }S_*(M)\xrightarrow{\ E_\#\ }S_*(\R^d)
\]
would be a homological almost embedding, contradicting Lemma~\ref{lem:nonembedding}. This proves \eqref{eq:hit}.

\emph{Moving a small set away from $Q$.}
The volume of an $r$-neighborhood of $Q$ in $M$ is $O(r^{d-b})=O(r^a)$ for small $r$. Indeed, each of the finitely many simplices is covered by $O(r^{-b})$ balls of radius $r$, and balls of radius $2r$ in $M$ have volume $O(r^d)$ uniformly. For a vector $v$ uniform on a sufficiently small fixed ball about zero in $\R^D$, put $F_v(x)=\pi(x+v)$. These maps are uniformly Lipschitz on $M$ and uniformly close to the identity. For each fixed $x$, the law of $F_v(x)$ has density bounded uniformly relative to volume on $M$. To see this, use normal bundle coordinates $(y,\nu)\mapsto y+\nu$ on a closed tube strictly inside the projection domain. The volume Jacobian is bounded there, and the normal fibers within this tube have uniformly bounded volume. Integration over the fibers gives the bound after division by the volume of the translation ball.

If $F_v(B_M(x,r))$ meets $Q$, the point $F_v(x)$ is within $O(r)$ of $Q$. The latter event is measurable by continuity. The hitting event is also measurable, by exhausting the open ball with compact sets and using closedness of the corresponding hitting events. With a constant $A$ independent of the ball, the two estimates give
\[
 \Prob\{F_v(B_M(x,r))\cap Q\ne\varnothing\}\le A r^a .
\]
Increasing $A$ handles large $r$. Fix $c>0$ with $Ac<1$. Whenever a compact set has content below $c$, apply the union bound to a finite open ball cover of cost below $c$. Some $F_v$ takes that set off $Q$.

\emph{From separated pieces to a continuum.}
For $h>0$ divide $B$ into equivalence classes under finite chains of steps of length less than $h$ in $B$. These classes are at least $h$ apart, hence compact and finite in number. Suppose all had content below $c$. For each class $B_i$ choose a translation $v_i$ as above and a smooth cutoff $0\le\chi_i\le1$ equal to one on $B_i$, with pairwise disjoint supports. Then
\[
 g_0(x)=\pi\left(x+\sum_i\chi_i(x)v_i\right)
\]
takes $B$ off $Q$. The translation radius can be fixed at the outset small enough to meet both uniform bounds for \eqref{eq:hit} with room to spare. Compactness preserves avoidance under a further sufficiently small perturbation $g_w(x)=\pi(g_0(x)+w)$. The map $(x,w)\mapsto g_w(x)$ is a submersion because its parameter differential is onto. By parametric transversality one can choose arbitrarily small $w$ giving transversality to all the finitely many open simplices. This contradicts \eqref{eq:hit}.

At every scale there is therefore a class with content at least $c$. For $h=2^{-m}$, $m\ge1$, the partitions refine, and every ancestor of such a class also has content at least $c$. Finite branching yields a nested sequence of these classes. Their intersection $C$ is nonempty and compact, and every open cover of $C$ covers an entire class sufficiently far down the sequence. Thus $\mathcal H^a_\infty(C)\ge c$. If $C$ were disconnected, it would split into two nonempty compact sets with neighborhoods separated by a positive distance. Eventually their union would contain a whole class meeting both neighborhoods, with step size smaller than their separation. This contradicts the defining chain condition.
\end{proof}

\section{Population estimates and sharp examples}\label{sec:upper}

\subsection{Large errors and volume}
For small $r$, uniformly in $x\in M$,
\begin{equation}\label{eq:balls}
 c_0 r^d\le\mu(B_M(x,r))\le C_0 r^d .
\end{equation}
This follows from compactness, smooth local charts and the density bounds. We will use
\begin{equation}\label{eq:h}
 h=\frac{\epsilon}{4(1+L^2)} .
\end{equation}
Since $\Lip(e)\le1+L^2$, every point within $2h$ of $B_\epsilon$ has error at least $\epsilon/2$.

\begin{proof}[Proof of Theorem~\ref{th:main}\textup{(i)}]
For the general bound we recall the single-point obstruction of \cite{ks}. Fix a tube of radius $\epsilon>0$ about $M$ admitting nearest-point projection $\pi$. If $e(x)<\epsilon$ everywhere, the map $\pi\circ D_0\circ E$ would be homotopic to the identity by projecting straight segments. It factors through the open set of codes whose decoder values lie in the tube. Every open subset of $\R^d$ has zero ordinary homology in degree $d$, since each component is a noncompact $d$-manifold. This contradicts $H_d(M;\F)=\F$. One ball of radius $h$ about a point of $B_\epsilon$ now gives the bound by \eqref{eq:balls}.

Under the intermediate homology hypothesis, use instead $\epsilon$ and $C$ from Theorem~\ref{th:connected}. A maximal $h$-separated set in $C$ has at least $ch^{-a}$ elements because its open $h$-balls cover $C$. Its disjoint $h/3$-balls have total mass $\gtrsim h^{d-a}$ and error at least $\epsilon/2$ throughout. This gives $R_M(L)\gtrsim L^{-2(d-a)}$.
\end{proof}

\subsection{A chart near a skeleton}
The upper bounds use exact reconstruction on a large subset. Suppose that for all sufficiently small $\delta>0$ a subset $G_\delta\subset M$ admits an injection $f_\delta\colon G_\delta\to\R^d$ with
\begin{equation}\label{eq:chart}
 \mu(M\setminus G_\delta)\lesssim\delta^\beta,\qquad
 \Lip(f_\delta)\le A/\delta,\qquad \Lip(f_\delta^{-1})\le A .
\end{equation}
Rescale $f_\delta$ by $\sqrt\delta$ and extend this map and its inverse separately by Kirszbraun's theorem. Project the decoder onto a fixed closed Euclidean ball containing $M$. Both maps now have Lipschitz constants at most $A/\sqrt\delta$. They reconstruct $G_\delta$ exactly and the error is bounded by the diameter of the fixed ball everywhere. Taking $\delta=A^2/L^2$ gives $R_M(L)\lesssim L^{-2\beta}$.

\begin{proof}[Proof of Theorem~\ref{th:main}\textup{(ii)}]
Let $S$ be the given $k$-skeleton. A small open neighborhood $U$ deformation retracting to $S$ has trivial tangent bundle by homotopy invariance of vector bundles. Such a neighborhood can be obtained by taking a sufficiently small open star in a subdivision. Take $U$ proper, so none of its components is compact, since $M$ is connected. Hirsch's open-manifold immersion theorem~\cite[Theorem~4.7]{hirsch} gives an immersion $f\colon U\to\R^d$.

For a real $d\times D$ matrix $A$ write $f_A(x)=f(x)+Ax$. On a fixed compact neighborhood of $S$ in $U$ a sufficiently small $A$ preserves immersivity. For two open simplices of $S$, possibly the same, consider the triples $(x,y,A)$ with $x,y$ in these simplices, $x\ne y$, and $f_A(x)=f_A(y)$. The derivative with respect to $A$ of the difference is onto since $x-y\ne0$. The triples form a manifold of dimension at most $dD+2k-d<dD$. Its projection to the matrix space has measure zero by Sard's theorem. There are only finitely many pairs of simplices. Hence some small $A$ makes $f_A$ injective on $S$. It is injective on a neighborhood as well. Otherwise pairs of distinct points approaching $S$ with equal images would have convergent subsequences, contradicting injectivity on $S$ if the limits differ and local injectivity if they agree. Restricting to a smaller compact neighborhood gives a bi-Lipschitz chart by the local inverse theorem and compactness.

In the barycentric subdivision define $t(x)$ as the sum of coordinates at vertices corresponding to original faces of dimension at most $k$. Then $\{t=1\}=S$. Each top simplex has $k+1$ such vertices. In affine coordinates one may omit a coordinate outside this group, so that $t<\delta$ restricts the first $k+1$ coordinates to a simplex of volume $O(\delta^{k+1})$. Summing over finitely many top simplices gives
\[
 \mu\{t<\delta\}\lesssim\delta^{k+1}.
\]
Choose $0<t_*<1$ so that $\{t\ge t_*\}$ lies in the chart. Let $0<\delta<t_*$ and let $s\colon[0,1]\to[0,1]$ be the increasing piecewise affine map carrying $0,\delta,1$ to $0,t_*,1$, respectively. On each simplex divide the coordinates into two blocks $u,v$ of sums $t,1-t$ and set
\[
 \Phi_\delta(u,v)=
 \left(\frac{s(t)}{t}u,\ \frac{1-s(t)}{1-t}v\right),
\]
with zero blocks left zero. These formulas agree on common faces and give a homeomorphism, whose inverse uses $s^{-1}$.

For the first block and $0<t'\le t$, the triangle inequality gives
\[
 \begin{aligned}
 \left\|s(t)\frac{u}{t}-s(t')\frac{u'}{t'}\right\|_1
 &\le |s(t)-s(t')|+\frac{s(t')}{t}\bigl(\|u-u'\|_1+|t-t'|\bigr)\\
 &\le 3\Lip(s)\|u-u'\|_1 .
 \end{aligned}
\]
The case $t'=0$ follows directly. The other block uses $r\mapsto1-s(1-r)$. Since $\Lip(s)=O(\delta^{-1})$ and $\Lip(s^{-1})=O(1)$, the corresponding forward and inverse bounds hold on every simplex. They hold globally in the piecewise Euclidean path metric by taking infima over paths made of simplex segments.

For completeness, write $d_T$ for this path metric and $d_M$ for Riemannian distance. The simplex differential bounds give $d_M\le K d_T$. For the reverse direction the parametrization of each closed simplex has a Lipschitz inverse on its image by local smooth embedding and compactness. Use a common bound $K$ for the finitely many simplices. Along a unit-speed minimizing geodesic $\gamma$, for each fixed $t$ and all $s$ sufficiently close to $t$, the two points $\gamma(s),\gamma(t)$ lie in a common closed simplex. Indeed the union of all closed simplices missing $\gamma(t)$ is compact and misses it by a positive distance if nonempty. A straight segment in simplex coordinates gives $d_T(\gamma(t),\gamma(s))\le K|s-t|$. The closed set of times satisfying $d_T(\gamma(0),\gamma(t))\le Kt$ contains zero, and the local estimate extends it to the right of any maximum before the endpoint. Hence $d_T\le K d_M$ even if the geodesic crosses faces infinitely often. Finally $d_M$ and chordal distance are comparable by local charts and compactness.

Composing $\Phi_\delta$ on $\{t\ge\delta\}$ with the chart gives \eqref{eq:chart} with $\beta=k+1$. This proves the upper bound.
\end{proof}

\subsection{Spheres, products and surfaces}
On the round unit $S^b$ omit the open cap of angular radius $\delta$ about the south pole. Map polar coordinates $(\theta,u)$ from the north pole to $\theta u\in\R^b$, sending the north pole to zero. For two points the squared chordal and image distances are respectively
\[
 4\sin^2((\theta-\phi)/2)+\sin\theta\sin\phi\,\|u-v\|^2,\qquad
 (\theta-\phi)^2+\theta\phi\|u-v\|^2 .
\]
Since $\delta\lesssim\sin\theta/\theta\le1$ on the retained interval, the Lipschitz bounds of \eqref{eq:chart} hold, uniformly in the center of the omitted cap. The cap has mass $O(\delta^b)$. This proves the sphere upper bound, which matches Theorem~\ref{th:main}(i).

For $S^a\times S^b$, $1\le a\le b$, apply this map to the second factor and use
\[
 S^a\times\overline B_\pi^b\longrightarrow\R^{a+b},\qquad
 (x,y)\longmapsto ((2\pi+y_1)x,y_2,\ldots,y_b),
\]
where $\overline B_\pi^b$ is the closed radius-$\pi$ ball centered at zero. The first block has norm between $\pi$ and $3\pi$, so normalization recovers $x$ and the norm recovers $y_1$ with uniformly bounded Lipschitz constants. This gives \eqref{eq:chart} with $\beta=b$. The nonzero $a$-dimensional homology gives the matching lower bound. The constructions transport to any fixed smooth embedding via a smooth diffeomorphism, since it is bi-Lipschitz on compact manifolds and changes volume by bounded factors.

On a nonspherical closed connected surface the classification of surfaces gives $H_1(M;\F)\ne0$. The choices $a=1$ and $k=0$ in Theorem~\ref{th:main} give the order $L^{-2}$. The obstruction in Section~\ref{sec:complex} takes a familiar form here. The complex $K$ is the complete graph on five vertices. Removing a small disk around the unique intersection of the two cycles resolves the crossing. The portions outside the disk give the two opposite edges in the chain construction.

On a parallelizable $d$-manifold with nonzero mod-two homology in degree $a=\lfloor d/2\rfloor\ge1$, take $k=\lceil d/2\rceil-1$. The lower and upper exponents coincide. In particular, both $\mathbb T^3$ and $SO(3)\cong\mathbb{RP}^3$ have order $L^{-4}$, since they are Lie groups with nonzero first mod-two homology. On $S^3$ the order is $L^{-6}$.

\section{Random samples}\label{sec:sample}
The empirical infimum is measurable, being an infimum of continuous functions of the observations and hence upper semicontinuous. The exact interpolation event is also measurable. Indeed for fixed $L$ it is equivalent to existence of codes $y_i\in\R^d$ satisfying $y_1=0$ and
\[
 L^{-1}\|X_i-X_j\|\le\|y_i-y_j\|\le L\|X_i-X_j\|\qquad(1\le i,j\le n),
\]
by the same extension argument as for Corollary~\ref{cor:dist}. The codes are confined to a fixed compact ball, so projection of this closed relation gives a closed event.

\subsection{Sparse samples on every manifold}
\begin{proof}[Proof of Theorem~\ref{th:emp}\textup{(i)}]
Choose a finite open cover of $M$ by bi-Lipschitz charts of bounded image. Translate the chart images into pairwise separated boxes in $\R^d$. Let $\ell>0$ be a Lebesgue number for this cover. Connect two sample points when their distance is less than $\delta=A/L^2$, with $A$ a sufficiently large fixed constant.

If each component has diameter less than $\ell$, assign it a chart containing it. For points assigned the same chart, both Lipschitz bounds are uniform. For points assigned different charts the input distance is at least $\delta$ and the code distance is bounded above and below by fixed positive constants. Thus the map on the sample has Lipschitz constant at most $K/\delta$ and its inverse has constant at most $K$, where $K$ depends only on the chosen charts. Taking $A\ge K^2$, rescaling and extending as in \eqref{eq:chart} gives exact interpolation.

A component of diameter at least $\ell$ contains a simple path with $m=\lfloor\ell/(2\delta)\rfloor$ edges. For each ordered sequence of $m+1$ distinct indices, the conditional probability of each next edge given the earlier points is at most $C_0\delta^d$ by \eqref{eq:balls}. The expected number of such paths is at most
\[
 n(C_0 n\delta^d)^m .
\]
If $n\le cL^{2d}$ with $c$ sufficiently small, the parenthesis is at most $1/2$ and $m$ grows proportionally to $L^2$. The expectation tends to zero.
\end{proof}

\subsection{Uniform empirical bounds from a connected set}
\begin{proof}[Proof of Theorem~\ref{th:emp}\textup{(ii)}]
Fix $\epsilon$ from Theorem~\ref{th:connected} and $h$ from \eqref{eq:h}. Choose a deterministic maximal $h$-separated net $\mathcal N$ in $M$. Join centers at distance at most $3h$. By \eqref{eq:balls}, the net has at most $K h^{-d}$ vertices and the graph has degree bounded by a fixed $\Delta\ge2$, using the disjoint $h/3$-balls around the centers.

For any candidate pair, let $C$ be the connected set in Theorem~\ref{th:connected}. The vertices at distance less than $h$ from $C$ form a connected subgraph. Indeed, choose points of $C$ within $h$ of any two such vertices and join them in $C$ by a finite chain with steps less than $h$. Such chains exist by connectedness, since the equivalence classes for the step relation are relatively open. Approximating each intermediate point by a net point gives a walk in the subgraph. The $h$-balls of the entire subgraph cover $C$ by maximality of the net, so it contains at least $ch^{-a}$ vertices. Growing a tree in this subgraph gives a connected subset of exactly
\[
 m=\lfloor c_* h^{-a}\rfloor
\]
vertices for a sufficiently small fixed $c_*>0$. Throughout the union of their $h/3$-balls the error is at least $\epsilon/2$.

For each fixed connected $m$-vertex subset of the net, its disjoint balls have combined mass at least $c' m h^d$ by \eqref{eq:balls}. A binomial lower-tail inequality bounds the probability that their union contains fewer than $c'nmh^d/2$ observations by $\exp(-c''nmh^d)$. There are at most $K h^{-d}\Delta^{2m}$ subsets to test. A depth-first traversal of a spanning tree visits exactly the chosen set in $2(m-1)$ steps, so counting initial vertices and walks gives this bound. The probability that any of the tests fails is at most
\[
 K h^{-d}\exp\{2m\log\Delta-c'' n m h^d\}
 \le \exp(-c'''n h^{d-a})
\]
for $n\ge C_* h^{-d}$ and sufficiently large $C_*$. Here $m\asymp h^{-a}$ dominates $\log(1/h)$ since $a>0$. On the complementary event every pair of maps, including every data-dependent choice, has empirical mean squared error at least a constant times $m h^d\asymp h^{d-a}$.

For the matching upper bounds of the table, use one fixed pair constructed from \eqref{eq:chart} with discarded mass at most $K'L^{-2(d-a)}$. Its sample count there is dominated by a binomial variable of parameters $n$ and $K'L^{-2(d-a)}$ for large $L$. With probability tending to one the count is at most twice this binomial mean, since $nL^{-2(d-a)}\gtrsim L^{2a}$. The reconstruction error is uniformly bounded on the discarded set and zero elsewhere.
\end{proof}

\subsection{The spherical scale}
\begin{proof}[Proof of Theorem~\ref{th:emp}\textup{(iii)}]
Work in round coordinates as in Section~\ref{sec:upper}. Take $\delta=A/L^2$, with $A$ large enough for the cap construction. A maximal $2\delta$-separated set in angular distance gives at least $c'\delta^{-d}$ disjoint open caps of radius $\delta$ by the covering property and \eqref{eq:balls}. Each cap has mass at most $K\delta^d$. The number $Z$ of empty caps satisfies
\[
 \E Z\ge c'\delta^{-d}(1-K\delta^d)^n
 \ge c'\delta^{-d}\exp(-2Kn\delta^d)
\]
for large $L$. This diverges if $n\le cL^{2d}\log L$ and $c$ is sufficiently small. The indicators of emptiness have pairwise nonpositive covariance. For disjoint caps of masses $p,q$ this follows from $(1-p-q)^n\le(1-p)^n(1-q)^n$. Hence $\operatorname{Var}(Z)\le\E Z$ and an empty cap exists with high probability. Cutting there realizes exact interpolation.

For the lower bound take the fixed $\epsilon$ in the single-point obstruction and the scale $h$ of \eqref{eq:h}. As before there are at most $K h^{-d}$ centers in a deterministic maximal $h$-separated net. A binomial bound followed by a union bound shows that, except with probability at most $K h^{-d}\exp(-c'n h^d)$, every $h/3$-ball about these centers contains at least $c''nh^d$ observations. This probability of failure tends to zero for $n\ge CL^{2d}\log L$ with $C$ large. For each pair of maps one center lies within $h$ of a point of $B_\epsilon$, so the corresponding ball gives a lower bound of order $h^d$. The matching upper bound follows from a fixed cap as above, since now $nL^{-2d}\gtrsim\log L$.
\end{proof}

\section{Scope of the estimates}
For every fixed $p>0$ the same orders hold with $e^2$ replaced by $e^p$ in the population and empirical objectives, without taking a $p$th root. Every lower bound counts points with error above a fixed positive level, and the upper constructions have uniformly bounded error that vanishes off the discarded region.

The interpolation scales for spheres and for manifolds with nonzero intermediate mod-two homology are sharp up to constants. The transition within that scale remains open. The population estimates can leave a gap even when the interpolation scale is known. For instance, on $\mathbb{RP}^4$ the class in degree two gives a lower bound of order $L^{-4}$. The tangent bundle is nonorientable, and its first Stiefel--Whitney class remains nonzero on the one-skeleton since restriction to the one-skeleton is injective on $H^1$. Thus Theorem~\ref{th:main}(ii) gives only the upper bound $O(L^{-2})$. On $\mathbb{CP}^2$, by comparison, $k=1$ is available because every oriented real vector bundle over a graph is trivial. The degree-two obstruction then gives the matching order $L^{-4}$. More generally, it remains to determine how far one can enlarge the region admitting a single chart with the bounds in \eqref{eq:chart}. For a mod-two homology sphere the intermediate homology obstruction is absent, and the spherical cap argument uses the specific geometry of a standard sphere.

\section*{Acknowledgment and methodology}
The starting point was Kuang Huang's project description \emph{Dimension Reduction via Manifold and Deep Learning} in the 2024--25 undergraduate research project list of the Department of Mathematics at The Chinese University of Hong Kong (project 9). The quantitative questions here were developed separately.

GPT-6.3 Astra was used to formulate the conjectures, develop the constructions and proofs, search the literature, check the arguments and draft the manuscript. The proofs have not been formally verified.


\begin{thebibliography}{10}
\setlength{\itemsep}{1.8pt}\setlength{\parskip}{0pt}\setlength{\parsep}{0pt}
\bibitem{adams} H.~Adams, F.~Frick, M.~Harrison, N.~Sadovek and M.~Superdock.
\href{https://doi.org/10.1007/s41468-026-00259-7}{Quantifying discontinuity}.
\emph{J. Appl. Comput. Topol.} \textbf{10} (2026), article 31.

\bibitem{batson} J.~Batson, C.~G.~Haaf, Y.~Kahn and D.~A.~Roberts.
\href{https://doi.org/10.1007/JHEP04(2021)280}{Topological obstructions to autoencoding}.
\emph{J. High Energy Phys.} \textbf{04} (2021), article 280.

\bibitem{goaoc} X.~Goaoc, P.~Pat\'ak, Z.~Pat\'akov\'a, M.~Tancer and U.~Wagner.
\href{https://doi.org/10.4230/LIPIcs.SOCG.2015.507}{Bounding Helly numbers via Betti numbers}.
In \emph{31st International Symposium on Computational Geometry}, LIPIcs \textbf{34} (2015), 507--521. Full version, \arx{1310.4613v3}.

\bibitem{hirsch} M.~W.~Hirsch.
\href{https://doi.org/10.2307/1970318}{On imbedding differentiable manifolds in Euclidean space}.
\emph{Ann. of Math.} (2) \textbf{73} (1961), 566--571.

\bibitem{unavoidable} D.~Joji\'c, W.~Marzantowicz, S.~T.~Vre\'cica and R.~T.~\v Zivaljevi\'c.
Topology of unavoidable complexes. \arx{1603.08472v2} (2018).

\bibitem{ks} M.~D.~Kvalheim and E.~D.~Sontag.
Why should autoencoders work?
\emph{Trans. Mach. Learn. Res.} (2024). \arx{2310.02250}.

\bibitem{ks2} M.~D.~Kvalheim and E.~D.~Sontag.
Autoencoding dynamics: Topological limitations and capabilities.
\arx{2511.04807} (2025).

\bibitem{rez} A.~Reznikov and E.~B.~Saff.
\href{https://doi.org/10.1093/imrn/rnv342}{The covering radius of randomly distributed points on a manifold}.
\emph{Int. Math. Res. Not.} \textbf{2016} (2016), 6065--6094.

\bibitem{schild} G.~Schild.
\href{https://doi.org/10.1016/0166-8641(93)90135-Z}{Some minimal nonembeddable complexes}.
\emph{Topology Appl.} \textbf{53} (1993), 177--185.

\bibitem{sid} A.~Sidiropoulos, M.~B\u adoiu, K.~Dhamdhere, A.~Gupta, P.~Indyk, Y.~Rabinovich, H.~R\"acke and R.~Ravi.
\href{https://doi.org/10.1137/17M1113527}{Approximation algorithms for low-distortion embeddings into low-dimensional spaces}.
\emph{SIAM J. Discrete Math.} \textbf{33} (2019), 454--473.
\end{thebibliography}
\end{document}